\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,placeins,tikz}
\usepackage[title]{appendix}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\pdftrailerid{}
\pdfinterwordspaceon
\hypersetup{
  pdfauthor={Peter Graham},
  pdftitle={A finite still life solving two strong variants of Conway's unique father problem}
}

\newtheorem{theorem}{Theorem}

\newtheorem{connectingstep}{Connecting step}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\conv}{\operatorname{conv}}

\title{A finite still life solving two strong variants of Conway's unique father problem}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
In 1972, John Conway asked whether Conway's Game of Life admits a finite still life whose only predecessor is itself up to distant fading debris, and Ville Salo and Ilkka T\"orm\"a later proved a subpattern version while leaving open whether every live cell, or every lattice point in the convex hull of the live cells, can be forced in every whole-plane predecessor.
We resolve both open strengthenings affirmatively by constructing an explicit fourfold-rotationally symmetric finite still life of $444$ live cells inside a $38 \times 38$ bounding box.
For every whole-plane configuration (finite or infinite) whose one-step Game of Life image equals this still life, every one of its $444$ live cells must already be live and every one of the $588$ dead lattice points in its convex hull must already be dead.
Separate Python code verifies stability and the convex hull directly, while the forcing assertions reduce to a finite window with free exterior boundary whose Boolean constraint systems are refuted by DRAT proofs verified by DRAT-trim.
The configuration is a non-strict still life, so it does not settle the corresponding question for island-strict still lifes.

This work has not yet been reviewed by experts.
The proofs, computations, code and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}

In Conway's Game of Life, a finite still life can force not merely an interior subpattern in every whole-plane predecessor, but its entire set of live cells together with every dead lattice point inside the Euclidean convex hull of its support.
Salo and T\"orm\"a constructed a finite still life with a forced finite subpattern and left open whether the forced part can contain all live cells, or all lattice points of their convex hull~\cite{ST22}.

Let $g \colon \{0,1\}^{\Z^2} \to \{0,1\}^{\Z^2}$ denote the global transition map of Conway's Game of Life (\texttt{B3/S23}).
For each cell $c \in \Z^2$, let $N(c) = \{c + u : u \in \{-1,0,1\}^2 \setminus \{(0,0)\}\}$ be its eight Moore neighbors, and for $y \in \{0,1\}^{\Z^2}$ write $s_y(c) = \sum_{v \in N(c)} y(v)$.
Then
\begin{equation}\label{eq:life}
g(y)(c) = 1 \iff \bigl(s_y(c) = 3\bigr) \lor \bigl(y(c) = 1 \land s_y(c) = 2\bigr).
\end{equation}
The \emph{support} of a configuration $x \in \{0,1\}^{\Z^2}$ is $S(x) = \{c \in \Z^2 : x(c) = 1\}$.
A \emph{finite still life} is a configuration $x \in \{0,1\}^{\Z^2}$ with finite nonempty support $S(x)$ satisfying $g(x) = x$ (requiring nonempty support among the finite-population fixed points of~\cite{ST22} to exclude the trivial empty configuration).
We write $H(x) = \conv(S(x)) \cap \Z^2$ for the set of integer lattice points belonging to the Euclidean convex hull of $S(x) \subset \R^2$, boundary included.

In 1972, John Conway posed the \emph{unique father problem}~\cite{Wa72}, asking for a stable configuration whose only predecessor is itself ``with some fading junk some distance away not being counted.''
In an email dated August~24, 1992, Conway conjectured the existence of a still life ``of such delicacy that in some essential sense it is its only ancestor''~\cite{Co92}.
Because an isolated live cell at Chebyshev distance at least~$3$ from a finite still life dies in one step without affecting it, no finite still life has a literally unique whole-plane preimage; any formalization must specify which cells are forced in every preimage.
Ville Salo and Ilkka T\"orm\"a~\cite[Theorem~4]{ST22} settled a subpattern interpretation using a self-enforcing periodic agar (\emph{kynn\"os}), constructing a finite still life $x$ containing a finite subpattern $p$ that occurs at the same coordinates in every preimage $y \in \{0,1\}^{\Z^2}$ with $g(y) = x$.
At the same time, they observed that stronger versions stayed open: ``for example, we could require $p$ to contain all live cells of $x$, or all cells in their convex hull. These stay open''~\cite{ST22}.
We refer to these two strengthenings as \emph{Variant~A} \textup{(}all live cells forced\textup{)} and \emph{Variant~B} \textup{(}all convex-hull lattice points forced\textup{)}.

Subsequent community work on the ConwayLife forums~\cite{ConwayLife6830} reduced the population of still lifes reported to contain a forced subpattern, including a $153$-cell example by \texttt{400spartans} in September 2026 and a $152$-cell example by \texttt{Mrhumpyabutt} on November~27, 2026 (reporting $111$ required live and $140$ required dead cells).

In a January 2022 forum discussion, Matthias Merzenich asked how to formalize a ``complete'' unique-father still life as opposed to a compatible patch~\cite{Merzenich2022}, wording also reflected on LifeWiki's list of open problems~\cite{LifeWikiOpenProblem}; neither phrasing requires indecomposability into stable islands.
Theorem~\ref{thm:main} addresses only the two precise formulations quoted from Salo and T\"orm\"a above.
Separately, an \emph{island} is a connected component of the live cells under eight-neighbor adjacency, and a still life is \emph{strict} (island-indecomposable) if its islands cannot be partitioned into two or more nonempty groups that are each stable in isolation.

\begin{theorem}\label{thm:main}
Let $x \in \{0,1\}^{\Z^2}$ be the explicit fourfold-rotationally symmetric configuration supported in $B = [0,37]^2$ specified in Appendix~\ref{app:pattern}, with $|S(x)| = 444$ live cells and $|H(x)| = 1{,}032$ convex-hull lattice points ($444$ live and $588$ dead).
Then:
\begin{enumerate}
  \item[\textup{(a)}] $x$ is a finite still life, that is, $g(x) = x$ on all of $\Z^2$.
  \item[\textup{(b)}] \textup{(Variant~A: all live cells forced.)} For every $y \in \{0,1\}^{\Z^2}$ with $g(y) = x$, we have $y(c) = 1$ for every $c \in S(x)$.
  \item[\textup{(c)}] \textup{(Variant~B: convex hull forced.)} For every $y \in \{0,1\}^{\Z^2}$ with $g(y) = x$, we have $y(c) = x(c)$ for every $c \in H(x)$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:main}(c) implies Theorem~\ref{thm:main}(b); we state and verify both separately because they correspond to the two distinct questions posed in~\cite{ST22}.
No finiteness, periodicity, symmetry, or bounded-support assumption is placed on the predecessor $y$: arbitrary live cells may appear outside $H(x)$ as long as the whole-plane image satisfies $g(y) = x$.
The proof depends on a finite computer verification using DRAT-checked SAT refutations (Section~\ref{sec:verification}).

Two structural limits of Theorem~\ref{thm:main} merit explicit statement.
First, Salo and T\"orm\"a assume $g(y)=x$ on the whole plane, while our proof uses only agreement of the outputs on the padded square $W_1=[-1,38]^2$ around $B$.
Prescribing outputs only on the convex hull $H(x)$ does not force $y|_{H(x)} = x|_{H(x)}$ or even $y|_{S(x)} = 1$: removing $(0,9)$ from $S(x)$ and adding $(0,8)$, $(0,11)$, and $(0,12)$ (in zero-based column-row coordinates) yields a configuration whose one-step image is $S(x) \cup \{(0,11), (0,12), (1,7)\}$.
All three extra live cells lie outside $H(x)$, yet the input lacks the live cell $(0,9)$.
This rules out prescribing $H(x)$ alone and leaves open which additional outputs in $W_1$ are necessary.
Second, $x$ is non-strict.
Its $14$ islands consist of a $392$-cell body and thirteen $4$-cell islands, each at Chebyshev distance~$2$ from the main body.
The tub $\{(1,13),(2,12),(2,14),(3,13)\}$ forms a whole island, and both the tub and the remaining $440$ cells are stable separately, as are the two groups in each rotated split.
This example therefore does not establish the island-strict or $8$-connected case, which we leave open.

\paragraph{Proof overview.}
Guided heuristically by Salo and T\"orm\"a's self-enforcing \emph{kynn\"os} agar~\cite[\S3.2]{ST22}, we found $x$ by computational search.
Geometrically, $x$ is a $C_4$-symmetric $38 \times 38$ still life consisting of a $392$-cell central body surrounded by thirteen $4$-cell islands; the proof of Theorem~\ref{thm:main} is independent of the search heuristic and rests solely on the direct checks, Connecting step~\ref{conn:locality}, and the DRAT-verified SAT refutations.
Section~\ref{sec:locality} describes the geometry of $x$ and gives the finite-window locality reduction connecting the whole-plane statement of Theorem~\ref{thm:main} to the unsatisfiability of finite Boolean formulas on the window $[-2,39]^2$.
Section~\ref{sec:verification} details what separate Python code checks directly and what the DRAT-verified SAT certificates establish for Theorem~\ref{thm:main}.

\section{The still life and the locality reduction}\label{sec:locality}

We index the lattice $\Z^2$ by zero-based coordinates $(a,b)$ with $a$ increasing rightward and $b$ increasing downward, matching standard run-length-encoded (RLE) Game of Life files.
The configuration $x$ of Theorem~\ref{thm:main} has tight bounding box $B = [0,37]^2$ and is invariant under the $90^\circ$ rotation
\[
R(a,b) = (37 - b,\, a),
\]
so its $444$ live cells partition into $111$ disjoint $C_4$-orbits, each represented uniquely in the upper-left quadrant $[0,18]^2$.
Figure~\ref{fig:still_life} displays $x$ together with its convex hull $H(x)$ and the nested windows used in the proof.

\begin{figure}[t]
\centering
{\scriptsize Dotted: $W_2 = [-2,39]^2$ (preimage) \quad Dashed: $W_1 = [-1,38]^2$ (image) \quad Solid: $B = [0,37]^2$}\\[4pt]
\begin{tikzpicture}[scale=0.18]
  \draw[densely dotted, thick, black!55] (-2,-2) rectangle (40,40);
  \draw[dashed, thick, black!70] (-1,-1) rectangle (39,39);
  \draw[thin, black!45] (0,0) rectangle (38,38);
  \draw[very thin, black!10] (0,0) grid (38,38);
  \foreach \x/\y in {
    1/28, 1/26, 1/25, 1/23, 2/29, 2/27, 2/26, 2/24, 2/22, 2/21, 2/19, 2/18,
    3/29, 3/28, 3/27, 3/26, 3/25, 3/23, 3/22, 3/20, 3/18, 3/15, 3/14, 4/29,
    4/28, 4/26, 4/25, 4/24, 4/23, 4/22, 4/21, 4/19, 4/16, 4/15, 4/13, 4/11,
    4/10, 5/31, 5/29, 5/27, 5/25, 5/24, 5/23, 5/21, 5/19, 5/18, 5/17, 5/16,
    5/13, 5/12, 5/10, 5/9, 5/7, 5/6, 6/32, 6/30, 6/29, 6/27, 6/26, 6/24,
    6/22, 6/20, 6/15, 6/14, 6/12, 6/9, 6/8, 6/5, 7/32, 7/30, 7/28, 7/26,
    7/23, 7/21, 7/20, 7/18, 7/17, 7/16, 7/14, 7/11, 7/10, 7/7, 7/6, 8/31,
    8/29, 8/28, 8/26, 8/25, 8/24, 8/23, 8/21, 8/19, 8/18, 8/17, 8/15, 8/13,
    8/12, 8/11, 8/9, 8/8, 8/6, 8/5, 8/4, 8/3, 8/2, 9/32, 9/31, 9/29,
    9/27, 9/25, 9/22, 9/20, 9/19, 9/18, 9/16, 9/14, 9/13, 9/10, 9/8, 9/7,
    9/4, 9/3, 9/1, 10/33, 10/32, 10/30, 10/28, 10/27, 10/24, 10/22, 10/21, 10/16,
    10/15, 10/12, 10/10, 10/9, 10/6, 10/5, 10/3, 10/2, 11/33, 11/30, 11/29, 11/26,
    11/25, 11/24, 11/23, 11/20, 11/19, 11/18, 11/17, 11/14, 11/13, 11/12, 11/11, 11/8,
    11/7, 11/6, 11/4, 11/3, 11/2, 11/1, 12/32, 12/31, 12/29, 12/27, 12/26, 12/23,
    12/21, 12/20, 12/17, 12/15, 12/14, 12/11, 12/9, 12/8, 12/5, 12/4, 12/3, 12/1,
    13/33, 13/32, 13/29, 13/28, 13/26, 13/23, 13/22, 13/20, 13/17, 13/16, 13/14, 13/11,
    13/10, 13/8, 13/6, 13/5, 13/4, 13/2, 14/34, 14/31, 14/30, 14/28, 14/26, 14/25,
    14/24, 14/23, 14/20, 14/19, 14/18, 14/17, 14/14, 14/13, 14/12, 14/11, 14/8, 14/7,
    14/5, 14/4, 14/3, 14/1, 15/34, 15/33, 15/31, 15/29, 15/27, 15/25, 15/22, 15/21,
    15/19, 15/16, 15/15, 15/13, 15/10, 15/9, 15/6, 15/4, 15/3, 15/2, 16/33, 16/32,
    16/30, 16/28, 16/27, 16/24, 16/22, 16/21, 16/18, 16/16, 16/15, 16/12, 16/10, 16/8,
    16/7, 16/5, 16/4, 16/2, 17/32, 17/30, 17/29, 17/26, 17/25, 17/24, 17/23, 17/20,
    17/19, 17/18, 17/17, 17/14, 17/13, 17/12, 17/11, 17/9, 17/7, 17/6, 17/3, 18/35,
    18/34, 18/32, 18/30, 18/29, 18/28, 18/26, 18/23, 18/21, 18/20, 18/17, 18/15, 18/14,
    18/11, 18/9, 18/8, 18/5, 18/4, 18/2, 19/35, 19/33, 19/32, 19/29, 19/28, 19/26,
    19/23, 19/22, 19/20, 19/17, 19/16, 19/14, 19/11, 19/9, 19/8, 19/7, 19/5, 19/3,
    19/2, 20/34, 20/31, 20/30, 20/28, 20/26, 20/25, 20/24, 20/23, 20/20, 20/19, 20/18,
    20/17, 20/14, 20/13, 20/12, 20/11, 20/8, 20/7, 20/5, 21/35, 21/33, 21/32, 21/30,
    21/29, 21/27, 21/25, 21/22, 21/21, 21/19, 21/16, 21/15, 21/13, 21/10, 21/9, 21/7,
    21/5, 21/4, 22/35, 22/34, 22/33, 22/31, 22/28, 22/27, 22/24, 22/22, 22/21, 22/18,
    22/16, 22/15, 22/12, 22/10, 22/8, 22/6, 22/4, 22/3, 23/36, 23/34, 23/33, 23/32,
    23/30, 23/29, 23/26, 23/25, 23/24, 23/23, 23/20, 23/19, 23/18, 23/17, 23/14, 23/13,
    23/12, 23/11, 23/9, 23/7, 23/6, 23/3, 24/35, 24/33, 24/32, 24/31, 24/29, 24/27,
    24/26, 24/23, 24/21, 24/20, 24/17, 24/15, 24/14, 24/11, 24/9, 24/8, 24/5, 24/4,
    25/36, 25/34, 25/33, 25/32, 25/29, 25/28, 25/26, 25/23, 25/22, 25/20, 25/17, 25/16,
    25/14, 25/11, 25/10, 25/8, 25/6, 25/5, 26/36, 26/35, 26/34, 26/33, 26/31, 26/30,
    26/29, 26/26, 26/25, 26/24, 26/23, 26/20, 26/19, 26/18, 26/17, 26/14, 26/13, 26/12,
    26/11, 26/8, 26/7, 26/4, 27/35, 27/34, 27/32, 27/31, 27/28, 27/27, 27/25, 27/22,
    27/21, 27/16, 27/15, 27/13, 27/10, 27/9, 27/7, 27/5, 27/4, 28/36, 28/34, 28/33,
    28/30, 28/29, 28/27, 28/24, 28/23, 28/21, 28/19, 28/18, 28/17, 28/15, 28/12, 28/10,
    28/8, 28/6, 28/5, 29/35, 29/34, 29/33, 29/32, 29/31, 29/29, 29/28, 29/26, 29/25,
    29/24, 29/22, 29/20, 29/19, 29/18, 29/16, 29/14, 29/13, 29/12, 29/11, 29/9, 29/8,
    29/6, 30/31, 30/30, 30/27, 30/26, 30/23, 30/21, 30/20, 30/19, 30/17, 30/16, 30/14,
    30/11, 30/9, 30/7, 30/5, 31/32, 31/29, 31/28, 31/25, 31/23, 31/22, 31/17, 31/15,
    31/13, 31/11, 31/10, 31/8, 31/7, 31/5, 32/31, 32/30, 32/28, 32/27, 32/25, 32/24,
    32/21, 32/20, 32/19, 32/18, 32/16, 32/14, 32/13, 32/12, 32/10, 32/8, 32/6, 33/27,
    33/26, 33/24, 33/22, 33/21, 33/18, 33/16, 33/15, 33/14, 33/13, 33/12, 33/11, 33/9,
    33/8, 34/23, 34/22, 34/19, 34/17, 34/15, 34/14, 34/12, 34/11, 34/10, 34/9, 34/8,
    35/19, 35/18, 35/16, 35/15, 35/13, 35/11, 35/10, 35/8, 36/14, 36/12, 36/11, 36/9
  } {
    \fill[blue!13] (\x,\y) rectangle ++(1,1);
  }
  \foreach \x/\y in {
    0/28, 1/29, 1/27, 1/24, 2/30, 2/28, 2/25, 2/23, 2/20, 3/30, 3/24, 3/21,
    3/19, 3/17, 3/16, 3/13, 4/31, 4/30, 4/27, 4/20, 4/18, 4/17, 4/14, 4/12,
    4/9, 4/8, 5/30, 5/28, 5/26, 5/22, 5/20, 5/15, 5/14, 5/11, 5/8, 6/31,
    6/28, 6/25, 6/23, 6/21, 6/19, 6/18, 6/17, 6/16, 6/13, 6/11, 6/10, 6/7,
    6/6, 6/4, 7/31, 7/29, 7/27, 7/25, 7/24, 7/22, 7/19, 7/15, 7/13, 7/12,
    7/9, 7/8, 7/5, 7/4, 7/3, 7/2, 8/33, 8/32, 8/30, 8/27, 8/22, 8/20,
    8/16, 8/14, 8/10, 8/7, 8/1, 9/33, 9/30, 9/28, 9/26, 9/24, 9/23, 9/21,
    9/17, 9/15, 9/12, 9/11, 9/9, 9/6, 9/5, 9/2, 9/0, 10/31, 10/29, 10/26,
    10/25, 10/23, 10/20, 10/19, 10/18, 10/17, 10/14, 10/13, 10/11, 10/8, 10/7, 10/4,
    10/1, 11/32, 11/31, 11/28, 11/27, 11/22, 11/21, 11/16, 11/15, 11/10, 11/9, 11/5,
    12/33, 12/30, 12/28, 12/25, 12/24, 12/22, 12/19, 12/18, 12/16, 12/13, 12/12, 12/10,
    12/7, 12/6, 12/2, 13/34, 13/31, 13/30, 13/27, 13/25, 13/24, 13/21, 13/19, 13/18,
    13/15, 13/13, 13/12, 13/9, 13/7, 13/3, 13/1, 14/33, 14/32, 14/29, 14/27, 14/22,
    14/21, 14/16, 14/15, 14/10, 14/9, 14/6, 14/2, 15/32, 15/30, 15/28, 15/26, 15/24,
    15/23, 15/20, 15/18, 15/17, 15/14, 15/12, 15/11, 15/8, 15/7, 15/5, 16/34, 16/31,
    16/29, 16/26, 16/25, 16/23, 16/20, 16/19, 16/17, 16/14, 16/13, 16/11, 16/9, 16/6,
    16/3, 17/34, 17/33, 17/31, 17/28, 17/27, 17/22, 17/21, 17/16, 17/15, 17/10, 17/8,
    17/5, 17/4, 17/2, 18/33, 18/31, 18/27, 18/25, 18/24, 18/22, 18/19, 18/18, 18/16,
    18/13, 18/12, 18/10, 18/7, 18/6, 18/3, 19/34, 19/31, 19/30, 19/27, 19/25, 19/24,
    19/21, 19/19, 19/18, 19/15, 19/13, 19/12, 19/10, 19/6, 19/4, 20/35, 20/33, 20/32,
    20/29, 20/27, 20/22, 20/21, 20/16, 20/15, 20/10, 20/9, 20/6, 20/4, 20/3, 21/34,
    21/31, 21/28, 21/26, 21/24, 21/23, 21/20, 21/18, 21/17, 21/14, 21/12, 21/11, 21/8,
    21/6, 21/3, 22/32, 22/30, 22/29, 22/26, 22/25, 22/23, 22/20, 22/19, 22/17, 22/14,
    22/13, 22/11, 22/9, 22/7, 22/5, 23/35, 23/31, 23/28, 23/27, 23/22, 23/21, 23/16,
    23/15, 23/10, 23/8, 23/5, 23/4, 24/36, 24/34, 24/30, 24/28, 24/25, 24/24, 24/22,
    24/19, 24/18, 24/16, 24/13, 24/12, 24/10, 24/7, 24/6, 24/3, 25/35, 25/31, 25/30,
    25/27, 25/25, 25/24, 25/21, 25/19, 25/18, 25/15, 25/13, 25/12, 25/9, 25/7, 25/4,
    26/32, 26/28, 26/27, 26/22, 26/21, 26/16, 26/15, 26/10, 26/9, 26/6, 26/5, 27/36,
    27/33, 27/30, 27/29, 27/26, 27/24, 27/23, 27/20, 27/19, 27/18, 27/17, 27/14, 27/12,
    27/11, 27/8, 27/6, 28/37, 28/35, 28/32, 28/31, 28/28, 28/26, 28/25, 28/22, 28/20,
    28/16, 28/14, 28/13, 28/11, 28/9, 28/7, 28/4, 29/36, 29/30, 29/27, 29/23, 29/21,
    29/17, 29/15, 29/10, 29/7, 29/5, 29/4, 30/35, 30/34, 30/33, 30/32, 30/29, 30/28,
    30/25, 30/24, 30/22, 30/18, 30/15, 30/13, 30/12, 30/10, 30/8, 30/6, 31/33, 31/31,
    31/30, 31/27, 31/26, 31/24, 31/21, 31/20, 31/19, 31/18, 31/16, 31/14, 31/12, 31/9,
    31/6, 32/29, 32/26, 32/23, 32/22, 32/17, 32/15, 32/11, 32/9, 32/7, 33/29, 33/28,
    33/25, 33/23, 33/20, 33/19, 33/17, 33/10, 33/7, 33/6, 34/24, 34/21, 34/20, 34/18,
    34/16, 34/13, 34/7, 35/17, 35/14, 35/12, 35/9, 35/7, 36/13, 36/10, 36/8, 37/9
  } {
    \fill[blue!55!black] (\x+0.07,\y+0.07) rectangle ++(0.86,0.86);
  }
  \draw[red!75!black, line width=1.05pt] (0.5,28.5) -- (2.5,30.5) -- (8.5,33.5) -- (28.5,37.5) -- (30.5,35.5) -- (33.5,29.5) -- (37.5,9.5) -- (35.5,7.5) -- (29.5,4.5) -- (9.5,0.5) -- (7.5,2.5) -- (4.5,8.5) -- cycle;
  \fill[red!75!black] (0.5,28.5) circle (0.30);
  \fill[red!75!black] (2.5,30.5) circle (0.30);
  \fill[red!75!black] (8.5,33.5) circle (0.30);
  \fill[red!75!black] (28.5,37.5) circle (0.30);
  \fill[red!75!black] (30.5,35.5) circle (0.30);
  \fill[red!75!black] (33.5,29.5) circle (0.30);
  \fill[red!75!black] (37.5,9.5) circle (0.30);
  \fill[red!75!black] (35.5,7.5) circle (0.30);
  \fill[red!75!black] (29.5,4.5) circle (0.30);
  \fill[red!75!black] (9.5,0.5) circle (0.30);
  \fill[red!75!black] (7.5,2.5) circle (0.30);
  \fill[red!75!black] (4.5,8.5) circle (0.30);
\end{tikzpicture}

\medskip
{\footnotesize
\tikz[baseline=-0.5ex]\fill[blue!55!black] (0,0) rectangle (0.22,0.22);\ Live cell ($444$)
\qquad
\tikz[baseline=-0.5ex]{\fill[blue!13] (0,0) rectangle (0.22,0.22);\draw[very thin,black!35] (0,0) rectangle (0.22,0.22);}\ Dead hull cell ($588$)
\qquad
\tikz[baseline=-0.5ex]{\draw[red!75!black,line width=1.0pt] (0,0.11)--(0.34,0.11);\fill[red!75!black] (0.17,0.11) circle (0.055);}\ $\partial\conv(S(x))$ ($12$ vertices)
}
\caption{The $444$-cell $C_4$-symmetric still life $x$ inside its tight bounding box $B = [0,37]^2$, its $12$-vertex convex hull boundary $\partial\conv(S(x))$ enclosing $588$ forced dead lattice points ($|H(x)| = 1{,}032$), the image window $W_1 = [-1,38]^2$, and the free preimage window $W_2 = [-2,39]^2$.}
\label{fig:still_life}
\end{figure}

The Euclidean convex hull $\conv(S(x))$ is a $C_4$-symmetric $12$-gon whose extreme vertices are the $C_4$-orbits of the three points $(0,9)$, $(2,7)$, and $(8,4)$.
Equivalently, a lattice point $(a,b) \in \Z^2$ lies in $H(x)$ if and only if $(a,b)$ and its three images under $R$ satisfy the three integer linear inequalities
\begin{equation}\label{eq:hull}
a + b \ge 9, \qquad a + 2b \ge 16, \qquad a + 5b \ge 28.
\end{equation}
The full list of twelve vertices and supporting half-planes appears in Table~\ref{tab:hull} of Appendix~\ref{app:pattern}.

To certify a universal statement over all whole-plane configurations $y \in \{0,1\}^{\Z^2}$ by a finite computation, we restrict to a finite image window around $B$ while leaving the outer preimage rim completely unconstrained.

\FloatBarrier
\begin{connectingstep}\label{conn:locality}
Let $x \in \{0,1\}^{\Z^2}$ have support $S(x) \subseteq B = [0, W-1] \times [0, H-1]$.
Fix an integer margin $M \ge 1$ and define the image window and preimage window
\[
W_1 = [-M,\, W-1+M] \times [-M,\, H-1+M], \qquad
W_2 = [-M-1,\, W+M] \times [-M-1,\, H+M].
\]
Let $P \subseteq B$ be any target set, and let $\Phi_{x,P,M}$ be a propositional formula over Boolean variables $\{y_u : u \in W_2\}$, optionally together with auxiliary variables whose values are uniquely determined by $\{y_u : u \in W_2\}$, that is satisfied by an assignment to $\{y_u : u \in W_2\}$ if and only if:
\begin{enumerate}
  \item[\textup{(1)}] for every $c \in W_1$, the local \texttt{B3/S23} image of $y$ at $c$ equals $x(c)$ \textup{(}where $x(c) = 0$ for $c \in W_1 \setminus B$\textup{)}; and
  \item[\textup{(2)}] there exists $c \in P$ such that $y_c \neq x(c)$.
\end{enumerate}
If $\Phi_{x,P,M}$ is unsatisfiable, then every whole-plane configuration $y \in \{0,1\}^{\Z^2}$ with $g(y) = x$ satisfies $y(c) = x(c)$ for every $c \in P$.
Indeed, suppose for contradiction that some whole-plane configuration $y \in \{0,1\}^{\Z^2}$ satisfies $g(y) = x$ on $\Z^2$ and $y(c_0) \neq x(c_0)$ for some $c_0 \in P$.
Let $\tilde{y} = y|_{W_2}$ be the restriction of $y$ to $W_2$.
For every cell $c \in W_1$, the closed Moore neighborhood $\{c\} \cup N(c) = c + \{-1,0,1\}^2$ is contained in $W_2$.
By~\eqref{eq:life}, the value $g(y)(c)$ depends solely on $y|_{\{c\} \cup N(c)} = \tilde{y}|_{\{c\} \cup N(c)}$.
Since $g(y)(c) = x(c)$ for all $c \in \Z^2$, the restriction $\tilde{y}$ satisfies condition~(1) on every $c \in W_1$, regardless of the values of $y$ outside $W_2$.
Because $P \subseteq B \subset W_2$ and $\tilde{y}(c_0) = y(c_0) \neq x(c_0)$, the restriction $\tilde{y}$ also satisfies condition~(2).
Extending $\tilde{y}$ deterministically to any auxiliary variables yields a satisfying assignment of $\Phi_{x,P,M}$, contradicting its unsatisfiability.
\end{connectingstep}

Notice that Connecting step~\ref{conn:locality} requires no extension theorem for local solutions: a satisfiable relaxation $\Phi_{x,P,M}$ need not lift to a global preimage, whereas an unsatisfiable relaxation unconditionally rules out every global preimage, finite or infinite, with arbitrary configurations outside $W_2$.
Setting $M = 1$ for $B = [0,37]^2$ gives $W_1 = [-1,38]^2$ ($1{,}600$ image equations) and $W_2 = [-2,39]^2$ ($1{,}764$ primary Boolean variables), with no unit assignments, periodic wrapping, or exterior zero assumptions on the rim $W_2 \setminus W_1$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For part~(a), since $S(x) \subseteq B = [0,37]^2$, every cell $c \in \Z^2 \setminus [-1,38]^2$ has $x(c) = 0$ and $s_x(c) = 0$, hence $g(x)(c) = 0 = x(c)$ automatically.
Direct evaluation of~\eqref{eq:life} over all $c \in [-2,39]^2$ verifies $g(x)(c) = x(c)$ at every remaining cell and confirms $|S(x)| = 444$.

For parts~(b) and~(c), since $S(x) \subseteq B = [0,37]^2$ and $B$ is convex, we have $H(x) \subseteq B$; the exact integer convex-hull check over $B$ described in Section~\ref{sec:verification} therefore certifies that $H(x) = \conv(S(x)) \cap \Z^2$ consists of the $444$ live cells of $S(x)$ together with exactly $588$ dead lattice points ($1{,}032$ points in total).
Setting $M = 1$ in Connecting step~\ref{conn:locality}, the DRAT-verified unsatisfiability of $\Phi_{x, S(x), 1}$ establishes part~(b), and the DRAT-verified unsatisfiability of $\Phi_{x, H(x), 1}$ establishes part~(c).
\end{proof}

\section{Computational verification}\label{sec:verification}

The pattern data and standalone Python verifier (sharing no code with the search) are distributed with this paper at

\noindent{\footnotesize\url{https://github.com/6/clank-lab/tree/unique-father-still-life-v1/results/unique-father-still-life}}

\noindent Using pinned upstream sources of CaDiCaL (version~3.0.1)~\cite{Biere2024} and DRAT-trim~\cite{WHH14}, the single verification command completes in about two to three minutes and separates direct finite checks from SAT proof verification as follows.

\begin{enumerate}
  \item \emph{Direct checks outside the SAT certificates.}
  Evaluating~\eqref{eq:life} on $[-2,39]^2$ confirms $g(x) = x$, population $444$, tight $38 \times 38$ extent, invariance under $R$, and exact agreement between the grid and RLE files.
  The same Python script verifies the $14$ king-graph islands, the four non-strictness tub splits, and the hull-only perturbation example in Appendix~\ref{app:encodings}.
  For the convex hull, it computes the $12$ vertices by Andrew's monotone chain, checks that each is live and strictly convex, certifies all $588$ dead hull sites by exact nonnegative integer barycentric weights in a fan triangulation, certifies all $412$ dead non-hull sites in $B$ by strictly separating hull edges, and asserts exact agreement with all twelve directed edges, half-planes, and live edge cells in Table~\ref{tab:hull}.
  Before generating any global formula, it exhaustively verifies both local encodings of~\eqref{eq:life}---a direct truth-table encoding (\texttt{truth512}, $0$ auxiliary variables) and a $4+4$ split unary neighbor-counter circuit (\texttt{unary}, $16$ deterministic auxiliary variables per output cell)---on all $2^{10} = 1{,}024$ combinations of desired output, center cell, and eight Moore neighbors.

  \item \emph{SAT certificates and DRAT proof checking.}
  For each target set $P \in \{S(x), H(x)\}$ and each local encoding in $\{\texttt{truth512}, \texttt{unary}\}$, the verifier emits $\Phi_{x,P,1}$ in DIMACS CNF format, asserts its variable, clause, and auxiliary counts against Table~\ref{tab:certs}, calls CaDiCaL to produce an unsatisfiability proof in DRAT format, and verifies the proof independently with DRAT-trim (requiring exit status~$0$ and exact status line \texttt{s VERIFIED}).
  The two local encodings share the window loop, variable indexing, convex-hull computation, mismatch clause, solver, and proof checker.

  \item \emph{Calibration and mutation checks.}
  On the $2 \times 2$ block still life, direct whole-plane evaluation confirms that deleting one corner yields a $3$-cell L-tromino whose one-step image is the exact block, and as a local SAT calibration both $M = 1$ window encodings return satisfiable formulas (solver exit~$10$).
  Deleting the live vertex $(28,0)$ breaks the direct stability check, altering the RLE breaks agreement with the grid, and mutating an entry in either Table~\ref{tab:certs} or Table~\ref{tab:hull} is rejected by the table assertions.
  Removing the mismatch clause makes each of the four formulas satisfiable ($y = x$, solver exit~$10$), and checking each unchanged DRAT proof against its weakened formula causes DRAT-trim to exit~$1$ with exact status line \texttt{s NOT VERIFIED}.
\end{enumerate}

The single verification command executes items~1--3 above.

\begin{table}[htbp]
\centering
\caption{Parameters of the four $M = 1$ unsatisfiability certificates for Theorem~\ref{thm:main}.}
\label{tab:certs}
\par\vspace{5pt}
\small
\begin{tabular}{llrrrl}
\toprule
Target $P$ & Local encoding & Variables & Clauses & Aux./cell & Proof status \\
\midrule
$S(x)$ (Variant A) & \texttt{truth512} & $1{,}764$ & $327{,}009$ & $0$ & \texttt{s VERIFIED} \\
$S(x)$ (Variant A) & \texttt{unary} & $27{,}364$ & $171{,}017$ & $16$ & \texttt{s VERIFIED} \\
$H(x)$ (Variant B) & \texttt{truth512} & $1{,}764$ & $327{,}009$ & $0$ & \texttt{s VERIFIED} \\
$H(x)$ (Variant B) & \texttt{unary} & $27{,}364$ & $171{,}017$ & $16$ & \texttt{s VERIFIED} \\
\bottomrule
\end{tabular}
\end{table}

The proof of Theorem~\ref{thm:main} relies on Connecting step~\ref{conn:locality}, the standalone Python verifier, the C and C++ compilers, and DRAT-trim.
In keeping with the AI disclosure in the abstract, the search for $x$, the verification code, and the manuscript were developed with AI assistance under the author's direction.

\section*{Acknowledgments}

The unique father problem was posed by John H.~Conway, and the two strong variants settled here were explicitly formulated as open problems by Ville Salo and Ilkka T\"orm\"a.
We also acknowledge the ConwayLife forum contributors and LifeWiki for documenting weak-form population reductions and open problems, Armin Biere and collaborators for CaDiCaL, and Nathan Wetzler, Marijn J.~H.~Heule, and Warren A.~Hunt, Jr.\ for DRAT-trim.

\begin{appendices}

\section{Complete specification of the still life and convex hull}\label{app:pattern}

The $444$-cell $C_4$-symmetric still life $x$ of Theorem~\ref{thm:main} is given in standard Game of Life RLE format below (origin at top-left $(0,0)$, tight bounding box $38 \times 38$, rule \texttt{B3/S23}).

{\small
\begin{verbatim}
x = 38, y = 38, rule = B3/S23
28bo$24bo2bobo$20bo2bobo2bobo$13bo2b2obobo2bo5bo$8b2o2bobo2b2obo6bo2b
2o$8bo2bo2b2o4bobo3bobobo$4bob2o2b2obo2b4obobobo2bo2bo$2b4o2b2o2b2obo
3bo2bob2obobobo$bo5bo2bo3bobo3bobo4bo2bob2o$obo2b2o2bob2o2bobo3bob2obo
bobo2bo$bo2bo2b2o2bob2o2b4o2bob2o2bobo$5bo3b2o4b2o4b2o4b2o2b2o$2bo3b2o
2bob2o2bob2o2bob2o2bobo2bo$bobo3bobo2b2obo2b2obo2b2obo2b2o2bo$2bo3bo2b
2o4b2o4b2o4bobo2b2o$5bob2o2b2obo2b2obo2b2obobobobo$3bo2bo2bobob2o2bob
2o2bob2o2bobo2bo$2bob2o2bobo4b2o4b2o4b2o2bob2o$3bo2b2o2bob2o2bob2o2bob
2obo3bobo$4bobo3bob2obo2b2obo2b2obo2b2o2bo$3b2obo2b2o4b2o4b2o4bobo2b2o
bo$3bo2bobo2b2obo2b2obo2b2obobo2bo2bo$5bobobobob2o2bob2o2bob2o2b2obo$
4b2o2bobo4b2o4b2o4b2o2bo3bo$3bo2b2o2bob2o2bob2o2bob2o2bobo3bobo$4bo2bo
bo2b2obo2b2obo2b2obo2b2o3bo$5b2o2b2o4b2o4b2o4b2o3bo$6bobo2b2obo2b4o2b
2obo2b2o2bo2bo$4bo2bobobob2obo3bobo2b2obo2b2o2bobo$4b2obo2bo4bobo3bobo
3bo2bo5bo$6bobobob2obo2bo3bob2o2b2o2b4o$6bo2bo2bobobob4o2bob2o2b2obo$
7bobobo3bobo4b2o2bo2bo$6b2o2bo6bob2o2bobo2b2o$7bo5bo2bobob2o2bo$7bobo
2bobo2bo$8bobo2bo$9bo!
\end{verbatim}
}

Table~\ref{tab:hull} lists the twelve extreme vertices of $\conv(S(x))$ in cyclic order together with the primitive integer linear inequalities defining the twelve supporting half-planes and the live boundary cells lying on each edge.
The vertices and edges form three $C_4$-orbits under $R(a,b) = (37 - b,\, a)$.

\begin{table}[htbp]
\centering
\caption{The twelve edges of $\conv(S(x))$, their primitive supporting half-planes $c_1 a + c_2 b \ge d$, and all live cells of $x$ lying on each edge.}
\label{tab:hull}
\par\vspace{5pt}
\small
\begin{tabular}{clll}
\toprule
Edge & Directed edge & Supporting half-plane & Live cells on edge \\
\midrule
1  & $(0,9) \to (2,7)$   & $a + b \ge 9$       & $(0,9), (1,8), (2,7)$ \\
2  & $(2,7) \to (8,4)$   & $a + 2b \ge 16$     & $(2,7), (4,6), (8,4)$ \\
3  & $(8,4) \to (28,0)$  & $a + 5b \ge 28$     & $(8,4), (13,3), (28,0)$ \\
4  & $(28,0) \to (30,2)$ & $-a + b \ge -28$    & $(28,0), (29,1), (30,2)$ \\
5  & $(30,2) \to (33,8)$ & $-2a + b \ge -58$   & $(30,2), (31,4), (33,8)$ \\
6  & $(33,8) \to (37,28)$& $-5a + b \ge -157$  & $(33,8), (34,13), (37,28)$ \\
7  & $(37,28) \to (35,30)$& $-a - b \ge -65$   & $(35,30), (36,29), (37,28)$ \\
8  & $(35,30) \to (29,33)$& $-a - 2b \ge -95$  & $(29,33), (33,31), (35,30)$ \\
9  & $(29,33) \to (9,37)$ & $-a - 5b \ge -194$ & $(9,37), (24,34), (29,33)$ \\
10 & $(9,37) \to (7,35)$  & $a - b \ge -28$    & $(7,35), (8,36), (9,37)$ \\
11 & $(7,35) \to (4,29)$  & $2a - b \ge -21$   & $(4,29), (6,33), (7,35)$ \\
12 & $(4,29) \to (0,9)$   & $5a - b \ge -9$    & $(0,9), (3,24), (4,29)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{SAT encoding counts and explicit perturbations}\label{app:encodings}

\paragraph{Clause counts of the two local encodings.}
At $M = 1$, the image window $W_1 = [-1,38]^2$ contains $1{,}600$ cells: $444$ live outputs and $1{,}156$ dead outputs.
Primary Boolean variables index $W_2 = [-2,39]^2$ bijectively via $v(a,b) = 1 + (a+2) + 42(b+2) \in \{1,\dots,1{,}764\}$.
\begin{itemize}
  \item \emph{Truth-table encoding} (\texttt{truth512}).
  Among the $2^9 = 512$ binary assignments to a cell and its eight Moore neighbors, exactly $\binom{8}{3} + \binom{8}{2} + \binom{8}{3} = 140$ yield output~$1$ under~\eqref{eq:life} and $372$ yield output~$0$.
  Forbidding each inconsistent $9$-literal cube gives $372$ clauses per live output and $140$ clauses per dead output, totaling $444 \cdot 372 + 1{,}156 \cdot 140 = 327{,}008$ local clauses, plus one mismatch disjunction clause ($327{,}009$ clauses, $1{,}764$ variables).
  \item \emph{Split unary-counter encoding} (\texttt{unary}).
  Each output cell introduces $16$ fresh deterministic auxiliary variables: two $2$-input sorting pairs per $4$-neighbor half ($4$ pairs, $8$ variables) merged into two $4$-threshold unary sums ($8$ variables), plus guard clauses matching the half-sum combinations permitted by~\eqref{eq:life}.
  This produces $117$ clauses per live output and $103$ clauses per dead output, totaling $444 \cdot 117 + 1{,}156 \cdot 103 + 1 = 171{,}017$ clauses over $1{,}764 + 1{,}600 \cdot 16 = 27{,}364$ variables.
\end{itemize}
In both encodings, the mismatch clause for Variant~A is $\bigvee_{c \in S(x)} \neg y_c$ ($444$ literals), and for Variant~B is $\bigl(\bigvee_{c \in S(x)} \neg y_c\bigr) \lor \bigl(\bigvee_{c \in H(x) \setminus S(x)} y_c\bigr)$ ($1{,}032$ literals).

\paragraph{Explicit non-strictness splits of $x$.}
Each listed tub $T_k$ forms a whole island.
Both $T_k$ and $S(x)\setminus T_k$ are stable in isolation, proving that $x$ is non-strict.
In each split the two groups share seven dead neighbors, each adjacent to just one live cell from each group.
\begin{align*}
T_0 &= \{(1,13),\,(2,12),\,(2,14),\,(3,13)\}, &
T_1 &= \{(23,2),\,(24,1),\,(24,3),\,(25,2)\}, \\
T_2 &= \{(34,24),\,(35,23),\,(35,25),\,(36,24)\}, &
T_3 &= \{(12,35),\,(13,34),\,(13,36),\,(14,35)\}.
\end{align*}

\paragraph{Hull-only perturbation counterexample.}
Let $y_{\mathrm{hull}}$ be obtained from $x$ by deleting the live cell $(0,9)$ and activating $(0,8)$, $(0,11)$, and $(0,12)$.
Direct evaluation of~\eqref{eq:life} yields $S(g(y_{\mathrm{hull}})) = S(x) \cup \{(0,11),(0,12),(1,7)\}$.
The points $(0,11)$ and $(0,12)$ violate $5a - b \ge -9$ (edge~12 of Table~\ref{tab:hull}, giving $-11$ and $-12$), while $(1,7)$ violates $a + b \ge 9$ (edge~1 of Table~\ref{tab:hull}, giving $8$), so all three lie outside $H(x)$; hence $g(y_{\mathrm{hull}})|_{H(x)} = x|_{H(x)}$ while $y_{\mathrm{hull}}(0,9) = 0 \neq 1 = x(0,9)$.

\end{appendices}


\begin{thebibliography}{9}

\bibitem{Biere2024}
Armin Biere, Tobias Faller, Katalin Fazekas, Mathias Fleury, Nils Froleyks, and Florian Pollitt,
\emph{CaDiCaL 2.0}, in: Computer Aided Verification (CAV 2024), Lecture Notes in Computer Science 14681, Springer, 2024, 133--152.
\href{https://doi.org/10.1007/978-3-031-65627-9_7}{doi:10.1007/978-3-031-65627-9\_7}.

\bibitem{Co92}
John~H. Conway,
Email to Dean Hickerson, \emph{LifeCA} mailing list, August~24, 1992.
Transcribed by Adam Goucher in \href{https://cp4space.hatsya.com/2022/01/14/conway-conjecture-settled/}{\emph{29-year-old Conway conjecture settled}}, January~14, 2022.

\bibitem{ConwayLife6830}
ConwayLife Forums,
\emph{Stable patterns which are not glider-constructible} (thread \texttt{t=6830}), including the September 2026 $153$-cell example (\texttt{400spartans}) and November~27, 2026 $152$-cell example (\texttt{Mrhumpyabutt}).
\url{https://conwaylife.com/forums/viewtopic.php?t=6830}.

\bibitem{LifeWikiOpenProblem}
LifeWiki,
\emph{Open problem} (listing open questions in Conway's Game of Life, including a ``complete'' unique-father still life).
\url{https://conwaylife.com/wiki/Problem}.

\bibitem{Merzenich2022}
Matthias Merzenich,
ConwayLife Forums post \texttt{p=142094}, January 2022 (discussing how to formalize a ``complete'' unique-father still life as opposed to a compatible patch).
\url{https://conwaylife.com/forums/viewtopic.php?p=142094}.

\bibitem{ST22}
Ville Salo and Ilkka T\"orm\"a,
\emph{What can oracles teach us about the ultimate fate of life?}, in: 49th International Colloquium on Automata, Languages, and Programming (ICALP 2022), Leibniz International Proceedings in Informatics (LIPIcs), volume 229, Schloss Dagstuhl--Leibniz-Zentrum f\"ur Informatik, 2022, 131:1--131:20.
\href{https://doi.org/10.4230/LIPIcs.ICALP.2022.131}{doi:10.4230/LIPIcs.ICALP.2022.131}.

\bibitem{Wa72}
Robert Wainwright, editor,
\emph{Lifeline}, volume~6, 1972. Cited in~\cite{ST22}.

\bibitem{WHH14}
Nathan Wetzler, Marijn J.~H. Heule, and Warren~A. Hunt~Jr.,
\emph{DRAT-trim: Efficient checking and trimming using expressive clausal proofs}, in: Theory and Applications of Satisfiability Testing (SAT 2014), Lecture Notes in Computer Science 8561, Springer, 2014, 422--429.
\href{https://doi.org/10.1007/978-3-319-09284-3_31}{doi:10.1007/978-3-319-09284-3\_31}.

\end{thebibliography}
\end{document}